\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\hi}{\mathrm{hi}}
\newcommand{\Pub}{\mathcal{P}}
\newcommand{\Priv}{\mathcal{Q}}
\newcommand{\F}{\mathbb{F}}

\title{A Time-Space Tradeoff for Shortest Paths\\ in the Batch-Dynamic CONGEST Model}
\hypersetup{pdftitle={A Time-Space Tradeoff for Shortest Paths in the Batch-Dynamic CONGEST Model},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the batch-dynamic CONGEST model the network is fixed, the edge labels change in batches, and every node keeps a state between batches from which its output can be read. We prove a lower bound on the number of rounds of an update in terms of the number $S$ of bits that each node stores. Maintaining exact single-source shortest path distances after the change of a single edge weight takes $\Omega(\min(\sqrt n/\log n,\ n\log n/(S+1)))$ rounds on networks with $n$ nodes and hop diameter $O(\log n)$. The bound holds for a weight decrease and for a weight increase, and for deterministic and randomized algorithms. Without a bound on the state, $O(D)$ rounds are known to suffice on networks of hop diameter $D$, and $O(\log n)$ bits per node suffice if the update time does not matter. So no algorithm reaches the optimal time and the optimal space together, even up to polylogarithmic factors. This answers, for a natural problem, the question whether such time-space tradeoffs exist in this model. We also prove the bound $\Omega(\min(\sqrt n/\log^2n,\ n/(S+1)))$ for breadth-first distances and directed reachability when a single edge is marked, and for $(3-\eps)$-approximate distances and shortest-path next hops after one weight decrease. For $(5-\eps)$-approximate distances we obtain a bound with $n^{1/3}$ in place of $\sqrt n$. The counting step and the choice of the parameters for deterministic algorithms are checked in Lean.
\end{abstract}

\section{Introduction}

Routers in a network whose links are fixed have to react to changing link weights. The \emph{batch-dynamic CONGEST model} of~\cite{src} describes this situation. The communication network is a fixed graph $G$ with $n$ nodes, $m$ edges and hop diameter $D$. The input is a labelling of the edges, for example by weights, and a batch changes the labels of $\alpha$ edges. Between batches each node keeps an auxiliary state, from which its part of the solution can be read. After a batch the nodes exchange messages of $O(\log n)$ bits per edge and round until each of them has a new valid state. Two quantities measure an algorithm: the number of rounds of an update, and the number of bits of the state of a node.

\paragraph{Previous best bounds.}
Every problem can be solved in $O(\alpha+D)$ rounds if each node stores the whole input, which takes $O(m\log n)$ bits per node \cite[Section~5]{src}. For minimum-weight spanning trees, $O(\alpha+D)$ rounds and $O(\log n)$ bits per node can be reached together \cite[Section~7]{src}. The lower bounds in~\cite{src} concern the number of rounds as a function of $\alpha$ and $D$. Lower bound techniques for the space are named there as a direction for future work, with the question whether some problems exhibit time-space tradeoffs, in the sense that optimal time and optimal space cannot be achieved at the same time \cite[Section~2.6]{src}. To our knowledge, no round lower bound in terms of the stored state was known in this model.

\paragraph{Main result.}
Single-source shortest paths is such a problem, already for batches that change one weight. Throughout, $\log$ is the logarithm to base $2$, and the bandwidth is $B=b\lceil\log n\rceil$ bits per edge, direction and round with an integer $b\ge1$. We write
\[
\lambda=\lfloor\log n\rfloor ,\qquad \Lambda=b\log n+b+2 .
\]

\begin{theorem}[one weight decrease, deterministic]\label{thm:det}
Let $n\ge256$ and $S\ge0$ be integers with $64(S+1)\le n(\lambda-2)$. For every deterministic batch-dynamic algorithm for exact single-source shortest paths with at most $S$ bits of state per node there are an $n$-node network of hop diameter at most $\log n+4$ with edge weights in $\{1,\dots,n\}$, a valid state for it, and a decrease of a single edge weight, on which the algorithm takes at least
\begin{equation}\label{eq:main}
\min\Big\{\frac{\sqrt n}{5\Lambda},\ \frac{n(\log n-3)}{64(S+1)}\Big\}
\end{equation}
rounds.
\end{theorem}

For constant $b$ this is $\Omega(\min(\sqrt n/\log n,\ n\log n/(S+1)))$. Randomness does not help by more than a constant factor.

\begin{theorem}[one weight decrease, randomized]\label{thm:rand}
Let $n$ and $S$ be as in Theorem~\ref{thm:det}, and let $T$ be an integer such that a randomized algorithm with at most $S$ bits of state per node, on every $n$-node network of hop diameter at most $\log n+4$ with edge weights in $\{1,\dots,n\}$, for every valid state and every decrease of a single weight, satisfies one of the following:
\begin{enumerate}
\item[(a)] it halts within $T$ rounds, and its outputs are all correct with probability at least $2/3$ (Monte Carlo);
\item[(b)] its outputs are always correct when it halts, and it halts within $T$ rounds with probability at least $2/3$ (Las Vegas).
\end{enumerate}
Then $T\ge\min\big\{\frac{\sqrt n}{18\Lambda},\,\frac{n(\log n-3)}{64(S+1)}\big\}$. If the outputs are always correct and the expected number of rounds is at most $T'$ in all these cases, then $3T'$ is at least this minimum. The nodes may share random bits.
\end{theorem}

\begin{corollary}\label{cor:tradeoff}
Let $b$ be fixed.
\begin{enumerate}
\item[(a)] An algorithm for exact single-source shortest paths with $O(\sqrt n\log n)$ bits per node takes $\Omega(\sqrt n/\log n)$ rounds for one weight decrease on some networks of hop diameter $O(\log n)$.
\item[(b)] Let $n\ge256$. If a deterministic algorithm handles every decrease of one weight on the networks of Theorem~\ref{thm:det} in $\tau$ rounds, $1\le\tau<\sqrt n/(5\Lambda)$, then $S+1\ge n(\log n-3)/(64\tau)$. In particular, $O(\log n)$ rounds require $\Omega(n)$ bits at some node.
\item[(c)] For one weight change, $O(D)$ rounds can be reached and are optimal, and $O(\log n)$ bits per node can be reached and are optimal, but no algorithm takes $O(D\log^cn)$ rounds with $O(\log^cn)$ bits per node on all networks, for any constant $c$.
\end{enumerate}
\end{corollary}

The same holds for a weight increase, and weaker forms of the output lead to the same tradeoff with one more logarithmic factor. Table~\ref{tab:results} lists the bounds; the precise statements are Theorems~\ref{thm:inc} to~\ref{thm:five}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{llll}
\toprule
Problem & Batch & Rounds, up to a constant factor & \\
\midrule
exact distances & weight decrease & $\min\{\sqrt n/\log n,\ n\log n/(S+1)\}$ & Thms.~\ref{thm:det}, \ref{thm:rand}\\
exact distances & weight increase & $\min\{\sqrt n/\log n,\ n\log n/(S+1)\}$ & Thm.~\ref{thm:inc}\\
breadth-first distances & edge marked & $\min\{\sqrt n/\log^2n,\ n/(S+1)\}$ & Thm.~\ref{thm:bfs}\\
$(3-\eps)$-approximate distances & weight decrease & $\min\{\sqrt n/\log^2n,\ n/(S+1)\}$ & Thm.~\ref{thm:apx}\\
$(5-\eps)$-approximate distances & weight decrease & $\min\{n^{1/3}/\log^{4/3}n,$ & Thm.~\ref{thm:five}\\
 & & \quad$(n/((S+1)\log^2n))^{1/3},\ \sqrt n/(S+1)\}$ & \\
directed reachability & arc marked & $\min\{\sqrt n/\log^2n,\ n/(S+1)\}$ & Thm.~\ref{thm:dir}\\
next hops to the source & weight decrease & $\min\{\sqrt n/\log^2n,\ n/(S+1)\}$ & Thm.~\ref{thm:hop}\\
\bottomrule
\end{tabular}
\caption{Lower bounds for one label change on $n$-node networks of hop diameter $O(\log n)$, for constant $b$ and $S$ bits of state per node, in the ranges of $S$ given in the theorems. The previous best bound in each row is the upper bound $O(D)$ with $O(m\log n)$ bits per node \cite[Section~5]{src}.}
\label{tab:results}
\end{table}

\paragraph{Overview of the proof.}
The network consists of a private part, which holds a secret matrix $M$ with $N$ rows and $p$ columns of $L$-bit numbers, and a public part, which does not depend on $M$ (Figure~\ref{fig:gadget}). The source $s$ is joined to nodes $v_1,\dots,v_N$ by heavy edges, and the edge from $v_i$ to $a_j$ carries the number $M_{ij}$ in its weight. From each $a_j$ a long path leads through the public part to an output node $x_j$. If the weight of $sv_i$ drops to $1$, the distances of $x_1,\dots,x_p$ reveal row $i$ of $M$.

The states before the update do not depend on $i$. Since each of the $N$ updates is possible, the output nodes together with what reaches them must be able to produce every row of $M$, that is, $NpL$ bits. The states of the public part hold at most half of this if $N$ is of order $(S+1)\sqrt n/L$ and the paths have length of order $\sqrt n$. So for an average $i$ an order of $pL$ bits have to travel from the private part to the output nodes during the update. The paths are too long for an update that is faster than their length. The only shortcut is a binary tree above the paths, which makes the hop diameter small, and only $O(\log n)$ tree edges per round carry information that is useful in time. This gives $pL=O(T\log^2n)$ for $T$ rounds, and $T=\Omega(\sqrt n/\log n)$ with $p$ of order $\sqrt n$ and $L$ of order $\log n$.

The paths with the tree and the moving cut through them come from the lower bounds for static CONGEST~\cite{static}. The new ingredient is the matrix of $N$ possible updates, set against the states of the public part. The result is a statement about space and not a static lower bound in another form: with unrestricted state the same updates take $O(\log n)$ rounds on the same networks \cite[Section~5]{src}.

\paragraph{Scope and limits.}
Only the state kept between batches is bounded. The local computation and the working memory during an update are unrestricted, and the bound holds even if every node knows the whole network with all identifiers. The instances have edge weights up to $n$ (up to $n^2$ for increases), and the bounds are for the worst case. For $\sqrt n\log n\ll S\ll n\log n$ we know no matching upper bound of order $n\log n/S$. In static CONGEST with a bound on the memory of a node during the computation, round lower bounds for listing cliques were shown in~\cite{memory}; that restriction is different from the one studied here.

\section{Model}\label{sec:model}

We use the model of \cite[Section~4]{src}. The network $G=(V,E)$ is undirected and connected, with $n$ nodes that have distinct identifiers of $O(\log n)$ bits. An input is a labelling of the edges. A graph problem assigns to each network, identifier assignment and labelling $\varphi$ a set of valid outputs, one value for each node. A batch-dynamic algorithm consists of the following parts.
\begin{itemize}
\item For each $G$ and $\varphi$, a nonempty set $\xi(G,\varphi)$ of valid states. A state $x$ gives a local state $x(v)$ to each node.
\item A function that maps the local state $x(v)$ to the output of $v$. For $x\in\xi(G,\varphi)$ these outputs must be valid for $\varphi$.
\item An algorithm in the CONGEST model for updates from $\varphi_1$ to $\varphi_2$. Each node starts with its local state $x_1(v)$, where $x_1\in\xi(G,\varphi_1)$, and with the old and the new labels of its incident edges. In each round every node sends at most $B$ bits to each neighbour, receives the messages of its neighbours and computes. Each node halts after finitely many rounds with a new local state $x_2(v)$, and $x_2\in\xi(G,\varphi_2)$ must hold. A node that halts announces this to its neighbours and sends and receives nothing afterwards.
\end{itemize}
Only the endpoints of a changed edge see the change, and the nodes do not know the number $\alpha$ of changed labels. The time of an update is the number of rounds until all nodes have halted. Any $x_1\in\xi(G,\varphi_1)$ may be the starting point.

\paragraph{Space.}
In~\cite{src} the space is the maximum number of bits needed to encode a local state $x(v)$ with $x\in\xi(G,\varphi)$. For a lower bound it has to be said what the code may depend on, since a code that depends on $\varphi$ could hide information. We assume that for each network with its identifiers there is one injective code that maps local states to binary strings. The code may depend on the network, but not on the labels. An algorithm has \emph{space $S$} if all code words of valid local states have length at most $S$. There are $2^{S+1}-1$ strings of length at most $S$.

\paragraph{Randomized algorithms.}
The random bits used during an update are independent of the labels and of the starting state. The nodes may have private bits and a common random string.

\paragraph{Problems.}
In the weighted problems the labels are integers in $\{0,\dots,n^C\}$ for a constant $C\ge1$ ($C\ge2$ for weight increases). The source $s$ is the node with the smallest identifier. For \emph{exact single-source shortest paths} the output of $v$ is the distance $d(s,v)$. For \emph{$c$-approximate} distances it is any value between $d(s,v)$ and $c\,d(s,v)$. For \emph{next hops} the output of $v\ne s$ is a neighbour of $v$ on a shortest path from $v$ to $s$. For \emph{breadth-first distances} the labels mark a subgraph: each edge is marked or unmarked, and the output of $v$ is its hop distance from $s$ in the marked subgraph, or $\infty$ if there is none. For \emph{directed reachability} a mark also has a direction, and the output of $v$ says whether a directed path of marked arcs leads from $s$ to $v$. Messages use all edges of $G$ in both directions, whatever the labels are.

\section{Networks with a private and a public part}\label{sec:general}

All theorems use the same public part and the same counting argument. We state both for a general class of instances.

\paragraph{The public part.}
Let $h\ge1$ and $p\ge1$ be integers, $Y=2^h$ and $\ell=Y-1$. The public part $\Pub$ consists of
\begin{itemize}
\item $p$ paths $c_{j,0},c_{j,1},\dots,c_{j,\ell}$ for $1\le j\le p$,
\item a complete binary tree with $Y$ leaves $t_0,\dots,t_\ell$ from left to right,
\item for $0\le c\le\ell$ an edge from the leaf $t_c$ to each of $c_{1,c},\dots,c_{p,c}$.
\end{itemize}
It has $|\Pub|=pY+2Y-1$ nodes. We write $x_j=c_{j,\ell}$ for the output nodes.

\begin{definition}\label{def:instance}
Let $N,R\ge1$. An \emph{$(N,R)$-family} with public part $\Pub$ consists of a network $G$ with fixed identifiers, labellings $\varphi_\mu$ of its edges for all $\mu=(\mu_1,\dots,\mu_N)$ with $\mu_i\in\{0,1\}^R$, and for each $\mu$ and each $i\in\{1,\dots,N\}$ a batch that turns $\varphi_\mu$ into $\varphi_{\mu,i}$, such that:
\begin{enumerate}
\item[(i)] the node set of $G$ is the disjoint union of $\Pub$ and a set $\Priv$ that contains nodes $a_1,\dots,a_p$; the edges inside $\Pub$ are those listed above, and the edges between $\Priv$ and $\Pub$ are $a_jc_{j,0}$ for $1\le j\le p$ and possibly one further edge that ends in $t_\ell$;
\item[(ii)] the labels of all edges with an end in $\Pub$ are the same in all labellings $\varphi_\mu$ and $\varphi_{\mu,i}$;
\item[(iii)] for each $i$ there is a function that maps the values at $x_1,\dots,x_p$ of any valid output for $\varphi_{\mu,i}$ to $\mu_i$.
\end{enumerate}
\end{definition}

We call $\Priv$ the private part.

\paragraph{The moving cut.}
For a tree node $u$ let $\hi(u)$ be the largest index of a leaf below $u$, with $\hi(t_c)=c$. For $0\le t\le\ell$ let
\[
B_t=\{c_{j,c}:1\le j\le p,\ c\ge t\}\cup\{u\text{ in the tree}:\hi(u)\ge t\}.
\]
Then $B_0=\Pub\supseteq B_1\supseteq\dots\supseteq B_\ell\ni x_1,\dots,x_p$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  n/.style={circle,draw,minimum size=6.6mm,inner sep=0pt,font=\footnotesize},
  b/.style={n,fill=black!18},
  lab/.style={font=\footnotesize,inner sep=1.5pt},
  light/.style={black!55}]
\node[n] (s) at (0,1.2) {$s$};
\node[n] (v1) at (1.8,2.2) {$v_1$};
\node[n] (v2) at (1.8,0.2) {$v_2$};
\node[n] (a1) at (4,2.2) {$a_1$};
\node[n] (a2) at (4,0.2) {$a_2$};
\foreach \c/\st in {0/n,1/n,2/b,3/b}{
  \node[\st] (c1\c) at (5.4+1.7*\c,2.2) {$c_{1,\c}$};
  \node[\st] (c2\c) at (5.4+1.7*\c,0.2) {$c_{2,\c}$};
  \node[\st] (t\c) at (5.4+1.7*\c,3.9) {$t_\c$};
  \draw[light] (t\c) -- (c1\c);
  \draw[light] (t\c) to[bend left=32] (c2\c);
}
\node[n] (u0) at (6.25,4.9) {$u_0$};
\node[b] (u1) at (9.65,4.9) {$u_1$};
\node[b] (r) at (7.95,5.9) {$r$};
\draw[light] (u0)--(t0) (u0)--(t1) (u1)--(t2) (u1)--(t3) (r)--(u1);
\draw[line width=1.6pt,->] (u0)--(r);
\draw (v1)--node[lab,above]{$W{+}M_{11}$}(a1) (v1)--(a2) (v2)--(a1) (v2)--node[lab,below]{$W{+}M_{22}$}(a2);
\draw[dashed] (s)--node[lab,above left]{$H\to1$}(v1) (s)--node[lab,below left]{$H$}(v2);
\foreach \j in {1,2}{\draw (a\j)--node[lab,above]{$1$}(c\j0) (c\j0)--(c\j1)--(c\j2)--(c\j3);}
\node[lab] at (10.5,1.6) {$x_1$};
\node[lab] at (10.5,-0.4) {$x_2$};
\end{tikzpicture}
\caption{The network of Theorem~\ref{thm:det} for $N=2$, $p=2$, $h=2$, $\ell=3$, without the padding nodes at $s$. The public part is everything to the right of $a_1,a_2$. The path edges have weight $1$, the grey edges and the tree edges weight $H$. Update $1$ lowers the weight of $sv_1$ to $1$; then $d(s,x_j)=W+M_{1j}+\ell+2$. The shaded nodes form $B_2$. In the next round the nodes of $B_3$ need only one message from outside $B_2$, the one on the thick tree edge.}
\label{fig:gadget}
\end{figure}

\begin{lemma}[edges into the moving cut]\label{lem:cut}
Let $0\le t<\ell$. In a network as in Definition~\ref{def:instance}, every edge between a node $u\in B_{t+1}$ and a node $w\notin B_t$ is either an edge from a tree node $u$ to its left child $w$, or the further edge that ends in $t_\ell$. There are at most $h-1$ edges of the first kind, and hence at most $h$ in total.
\end{lemma}

\begin{proof}
Let $u=c_{j,c}$ with $c\ge t+1$. Its neighbours are $c_{j,c-1}$, $c_{j,c+1}$ (if $c<\ell$) and $t_c$, and all of them lie in $B_t$. The node $a_j$ is a neighbour only of $c_{j,0}$, which is not in $B_{t+1}$.

Let $u$ be a tree node with $\hi(u)\ge t+1$. Its parent $u'$ has $\hi(u')\ge\hi(u)$ and lies in $B_t$. If $u$ is a leaf $t_c$, its other neighbours are the nodes $c_{j,c}$ with $c\ge t+1$, and for $c=\ell$ possibly a node of $\Priv$ through the further edge. If $u$ is an inner node, its right child has the same value $\hi$ and lies in $B_t$. Its left child $w$ may lie outside $B_t$, and then $\hi(w)\le t-1$. In this case $t$ is larger than $\hi(w)$ and smaller than $\hi(u)$, so the leaf $t_t$ lies below the right child of $u$, and $u$ is an ancestor of $t_t$. The leaf $t_t$ has $h$ proper ancestors, one on each level above the leaves. The one on the lowest level has two leaves below it, with indices $\hi(u)-1$ and $\hi(u)$, and $\hi(w)=\hi(u)-1\ge t$ in this case, so it is not counted. At most $h-1$ nodes $u$ remain, each with one left child.
\end{proof}

\begin{lemma}[one-way simulation]\label{lem:sim}
Consider an update $\varphi_\mu\to\varphi_{\mu,i}$ of an $(N,R)$-family with starting state $x$, an algorithm with fixed random bits $\rho$, and an integer $0\le T\le\ell$. There is a string $\tau_i$ of $Th(B+2)$ bits, a function of $\mu$, $x$, $i$ and $\rho$, such that the situation of every node of $B_T$ after $T$ rounds is determined by the family, $i$, $\rho$, the restriction of $x$ to $\Pub$ and $\tau_i$. If all nodes halt within $T$ rounds, this holds in particular for the outputs at $x_1,\dots,x_p$.
\end{lemma}

\begin{proof}
By the \emph{situation} of a node after $t$ rounds we mean everything it knows then, including whether it has halted and with which new state. For two adjacent nodes $w,u$ and a round we describe what $u$ receives from $w$ by $B+2$ bits: one bit says whether $w$ has halted, and the message, a string of length at most $B$, is one of fewer than $2^{B+1}$ strings. Let $\tau_i$ list this information for rounds $t+1=1,\dots,T$ and for the edges from outside $B_t$ into $B_{t+1}$, in a fixed order. By Lemma~\ref{lem:cut}, which applies since $t\le T-1<\ell$, there are at most $h$ such edges in each round; unused positions are filled with zeros.

We show by induction on $t\le T$ that the situations of the nodes of $B_t$ after $t$ rounds are determined. For $t=0$ we have $B_0=\Pub$. The initial situation of $u\in\Pub$ consists of its identifier, what it knows about the network, the random bits, the state $x(u)$, and the old and new labels of its incident edges. By~(ii) these labels do not depend on $\mu$ or $i$. For the step let $u\in B_{t+1}$. Its situation after $t+1$ rounds is determined by its situation after $t$ rounds, where $u\in B_{t+1}\subseteq B_t$, and by the messages of round $t+1$. A message from a neighbour in $B_t$ is determined by the situation of this neighbour after $t$ rounds, and the other messages are in $\tau_i$.

Since $T\le\ell$, the nodes $x_j=c_{j,\ell}$ lie in $B_T$. If they have halted within $T$ rounds, their situations contain their new states, which determine their outputs.
\end{proof}

\begin{lemma}[information bound]\label{lem:info}
Let an $(N,R)$-family with public part $\Pub$ be given, and an algorithm with space $S$ for its problem.
\begin{enumerate}
\item[(a)] If the algorithm is deterministic and takes at most $T$ rounds for each update $\varphi_\mu\to\varphi_{\mu,i}$ and each valid starting state, then $T\ge\ell+1$ or
\begin{equation}\label{eq:star}
NR\ \le\ (S+1)|\Pub|+N\,T\,h\,(B+2).
\end{equation}
\item[(b)] If the algorithm is randomized and satisfies (a) or (b) of Theorem~\ref{thm:rand} with the number $T$ for all these updates and all valid starting states, then $T\ge\ell+1$ or
\begin{equation}\label{eq:starr}
N\Big(\frac23R-1\Big)\ \le\ (S+1)|\Pub|+N\,T\,h\,(B+2).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $T\le\ell$ and $K=Th(B+2)$. For each $\mu$ we fix one valid state $x_\mu\in\xi(G,\varphi_\mu)$. It is chosen before the update and does not depend on $i$. Let $A(\mu)$ be the family of the code words of $x_\mu(u)$ for $u\in\Pub$. Each of them has at most $S$ bits, so $A$ takes fewer than $2^{(S+1)|\Pub|}$ values. The code is injective, hence $A(\mu)$ determines $x_\mu$ on $\Pub$.

(a) Let $\tau_i(\mu)\in\{0,1\}^K$ be the string of Lemma~\ref{lem:sim} for update $i$ with starting state $x_\mu$. By the lemma, $A(\mu)$ and $\tau_i(\mu)$ determine the outputs at $x_1,\dots,x_p$, and by~(iii) these determine $\mu_i$. So the map $\mu\mapsto(A(\mu),\tau_1(\mu),\dots,\tau_N(\mu))$ is injective. Its domain has $2^{NR}$ elements, and it takes at most $2^{(S+1)|\Pub|+NK}$ values. This is~\eqref{eq:star}.

(b) Let $\mu$ be uniformly distributed on $(\{0,1\}^R)^N$ and independent of the random bits $\rho$. In the Las Vegas case we stop the algorithm after $T$ rounds and let a node $x_j$ that has not halted by then output an arbitrary fixed value. In both cases the values read at $x_1,\dots,x_p$ after $T$ rounds belong to a valid output with probability at least $2/3$, for each fixed $\mu$ and $i$.

Fix $\rho$. By Lemma~\ref{lem:sim} the values read at $x_1,\dots,x_p$ are a function of $A=A(\mu)$ and $C_i=\tau_i(\mu,\rho)\in\{0,1\}^K$. By~(iii) we obtain from them an estimate of $\mu_i$. Let $\delta_i(\rho)$ be the probability, over $\mu$, that it is wrong. Since $\mu_i$ is uniform on $2^R$ values, the inequality of Fano gives $\mathsf H(\mu_i\mid A,C_i)\le1+\delta_i(\rho)R$, where $\mathsf H$ is the entropy in bits, and so the mutual information satisfies
\[
(1-\delta_i(\rho))R-1\ \le\ I(\mu_i;A,C_i)\ =\ I(\mu_i;A)+I(\mu_i;C_i\mid A)\ \le\ I(\mu_i;A)+K .
\]
The $\mu_i$ are independent, hence
\[
I(\mu;A)=\sum_{i=1}^NI(\mu_i;A\mid\mu_1,\dots,\mu_{i-1})=\sum_{i=1}^NI(\mu_i;A,\mu_1,\dots,\mu_{i-1})\ \ge\ \sum_{i=1}^NI(\mu_i;A),
\]
and $I(\mu;A)\le\mathsf H(A)\le(S+1)|\Pub|$. Summing over $i$ gives
\[
\sum_{i=1}^N\big((1-\delta_i(\rho))R-1\big)\ \le\ (S+1)|\Pub|+NK
\]
for each $\rho$. Now take the average over $\rho$. By independence of $\mu$ and $\rho$, the average of $\delta_i(\rho)$ is the average over $\mu$ of the error probability for fixed $\mu$, which is at most $1/3$. This is~\eqref{eq:starr}.
\end{proof}

In the proof only the outputs at round $T$ are used. So the bounds also hold for the weaker task in which the new outputs must be correct but the new states need not be valid, as long as each instance has some permitted starting state with space $S$.

\begin{lemma}[parameters]\label{lem:par}
Let $n\ge256$, let $L=1$ or $L=\lambda-2$, and let $S\ge0$ with $64(S+1)\le nL$. Put
\[
X=\min\Big\{\frac{\sqrt n}2,\ \frac{nL}{32(S+1)}\Big\},\qquad 2^h\le X<2^{h+1},\qquad Y=2^h
\]
and
\[
p=\Big\lfloor\frac n{4Y}\Big\rfloor,\qquad N=\Big\lceil\frac{4(S+1)Y}L\Big\rceil .
\]
Then:
\begin{enumerate}
\item[(a)] $h\ge1$, $2h+2\le\log n$, $p\ge8$ and $p\ge\frac25\sqrt n$;
\item[(b)] $N<n/8+1$, $p\le n/8$ and $1+2N+p+|\Pub|+n/16\le n$;
\item[(c)] $2(S+1)|\Pub|\le NpL$;
\item[(d)] if an integer $T\ge0$ satisfies $T\ge Y$ or~\eqref{eq:star} with $R=pL$, then
\[
T\ \ge\ \min\Big\{\frac{\sqrt n}4,\ \frac{nL}{64(S+1)},\ \frac{pL}{(\log n-2)\Lambda}\Big\};
\]
\item[(e)] if $T\ge Y$ or~\eqref{eq:starr} with $R=pL$ holds, then
\[
T\ \ge\ \min\Big\{\frac{\sqrt n}4,\ \frac{nL}{64(S+1)},\ \frac{pL/3-2}{(\log n-2)\Lambda}\Big\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $\sqrt n/2\ge8$ and $nL/(32(S+1))\ge2$, so $X\ge2$ and $h\ge1$. From $2^{h+1}\le\sqrt n$ we get $2h+2\le\log n$. Since $4Y\le2\sqrt n$, we have $n/(4Y)\ge\sqrt n/2\ge8$. So $p\ge8$, and $p>\sqrt n/2-1\ge\frac25\sqrt n$ because $\sqrt n\ge10$.

(b) $4(S+1)Y/L\le4(S+1)X/L\le n/8$ gives the bound on $N$. From $Y\ge2$ we get $p\le n/8$. Since $2Y\le pY$, we have $|\Pub|\le2pY-1\le n/2-1$. The sum is less than $1+(n/4+2)+n/8+(n/2-1)+n/16=2+15n/16\le n$.

(c) $2(S+1)|\Pub|\le4(S+1)Yp\le NLp$.

(d) If $T\ge Y$, then $T\ge Y>X/2$, which is the minimum of the first two terms. Otherwise~\eqref{eq:star} and~(c) give $NpL\le\frac12NpL+NTh(B+2)$, so $pL\le2hT(B+2)$. Here $2h\le\log n-2$ by~(a), and $B+2\le b(\log n+1)+2=\Lambda$.

(e) In the same way, \eqref{eq:starr} and (c) give $\frac23pL-1\le\frac12pL+Th(B+2)$, so $pL/3-2\le2hT(B+2)\le T(\log n-2)\Lambda$.
\end{proof}

\begin{lemma}[hop diameter]\label{lem:diam}
Let $G$ be a network as in Definition~\ref{def:instance}. If each node of $\Priv$ has hop distance at most $4$ from some node $c_{j,0}$, and any two nodes of $\Priv$ have hop distance at most $8$, then the hop diameter of $G$ is at most $2h+6$. With $h$ as in Lemma~\ref{lem:par} this is at most $\log n+4$.
\end{lemma}

\begin{proof}
Each node of $\Pub$ has hop distance at most $h+1$ from the root of the tree, so two nodes of $\Pub$ have distance at most $2h+2$. A node of $\Priv$ and a node of $\Pub$ have distance at most $4+(2h+2)$. Two nodes of $\Priv$ have distance at most $8\le2h+6$. The last claim is Lemma~\ref{lem:par}(a).
\end{proof}

\section{Exact distances, one weight decrease}\label{sec:dec}

\paragraph{The instance.}
Take $L=\lambda-2$ and $h,Y,p,N$ as in Lemma~\ref{lem:par}, $\ell=Y-1$, $W=2^L$ and
\[
H=2W+\ell+2 .
\]
The private part $\Priv$ consists of the source $s$, nodes $v_1,\dots,v_N$ and $a_1,\dots,a_p$, and $n-(1+N+p+|\Pub|)$ padding nodes, each joined only to $s$. By Lemma~\ref{lem:par}(b) the number of padding nodes is not negative, and the network has $n$ nodes. The identifiers are $1,\dots,n$, with $1$ for $s$. For a matrix $M\in\{0,\dots,W-1\}^{N\times p}$ the weights are as follows:
\begin{itemize}
\item $H$ on the edges $sv_i$, on the tree edges and on the edges $t_cc_{j,c}$;
\item $W+M_{ij}$ on the edges $v_ia_j$, for all $i$ and $j$;
\item $1$ on the path edges, on the edges $a_jc_{j,0}$ and on the edges to padding nodes.
\end{itemize}
Update $i$ lowers the weight of $sv_i$ from $H$ to $1$. The matrix $M$ corresponds to $\mu$ with $R=pL$, and $\mu_i$ is row $i$.

All weights are between $1$ and $n$, since $W=2^{\lambda-2}\le n/4$ and $H=2W+Y+1\le n/2+\sqrt n/2+1\le n$. The conditions of Lemma~\ref{lem:diam} hold: a padding node reaches $c_{1,0}$ through $s$, $v_1$ and $a_1$ in four steps, the other nodes of $\Priv$ are closer, and two nodes of $\Priv$ are at most three steps apart.

\begin{lemma}\label{lem:dist}
After update $i$, $d(s,x_j)=W+M_{ij}+\ell+2$ for $1\le j\le p$.
\end{lemma}

\begin{proof}
The path $s,v_i,a_j,c_{j,0},\dots,c_{j,\ell}$ has this length. It is at most $2W+\ell+1<H$, so a shortest path uses no edge of weight $H$. Without these edges, $s$ is adjacent only to $v_i$ and to padding nodes, and the path $c_{j,0},\dots,c_{j,\ell}$ is connected to the rest only through $a_j$. So a shortest path to $x_j$ goes from $s$ to $v_i$, then from $v_i$ to $a_j$ along edges between $v$-nodes and $a$-nodes, and then along the path. If the middle part is not the edge $v_ia_j$, it has at least three edges and costs at least $3W>W+M_{ij}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det}]
The instances form an $(N,pL)$-family: (i) and (ii) hold by construction, and (iii) follows from Lemma~\ref{lem:dist}. Let $T$ be the largest number of rounds that the algorithm takes for an update $\varphi_\mu\to\varphi_{\mu,i}$ and a valid starting state; if there is no largest number, there is nothing to prove. By Lemma~\ref{lem:info}(a), $T\ge Y$ or~\eqref{eq:star} holds, and Lemma~\ref{lem:par}(d) applies. We have $L=\lambda-2>\log n-3$, which gives $nL/(64(S+1))\ge n(\log n-3)/(64(S+1))$. Since $\log n\ge8$, we also have $\log n-3\ge\frac12(\log n-2)$, and with $p\ge\frac25\sqrt n$
\[
\frac{pL}{(\log n-2)\Lambda}\ \ge\ \frac{\frac25\sqrt n\,(\log n-3)}{(\log n-2)\Lambda}\ \ge\ \frac{\sqrt n}{5\Lambda}.
\]
Finally $\sqrt n/4\ge\sqrt n/(5\Lambda)$. So $T$ is at least~\eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rand}]
By Lemma~\ref{lem:info}(b), Lemma~\ref{lem:par}(e) applies to $T$. Put $y=\log n-2\ge6$. Then $L>y-1\ge\frac56y$, and with $p\ge\frac25\sqrt n$
\[
\frac{pL}3-2\ \ge\ \frac{\sqrt n\,y}9-2\ \ge\ \frac{\sqrt n\,y}{18},
\]
since $\sqrt n\,y/18\ge16\cdot6/18>2$. So the third term in Lemma~\ref{lem:par}(e) is at least $\sqrt n/(18\Lambda)$, and the first two terms are treated as before.

Let the expected number of rounds be at most $T'$ for an algorithm whose outputs are always correct. By Markov's inequality it takes more than $3T'$ rounds with probability at most $1/3$. So it satisfies~(b) of Theorem~\ref{thm:rand} with $T=\lfloor3T'\rfloor$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tradeoff}]
(a) follows from Theorem~\ref{thm:det} for deterministic and from Theorem~\ref{thm:rand} for randomized algorithms, since $n\log n/(S+1)=\Omega(\sqrt n)$; for large $n$ the condition on $S$ holds.

(b) If $64(S+1)\le n(\lambda-2)$, Theorem~\ref{thm:det} gives $\tau\ge n(\log n-3)/(64(S+1))$. Otherwise $S+1>n(\lambda-2)/64>n(\log n-3)/(64\tau)$, as $\tau\ge1$. For $\tau=O(\log n)$ and large $n$ the condition on $\tau$ holds.

(c) The time $O(D)$ for one change is reached in \cite[Section~5]{src}. It is optimal up to constants: on a path $u_1,\dots,u_n$ with source $u_1$, a change of the weight of $u_1u_2$ changes the output of $u_n$, which has hop distance $n-2=D-1$ from $u_2$, so at least $D-1$ rounds are needed. The state $x(v)=d(s,v)$ takes $O(\log n)$ bits and is sufficient, since after a batch the nodes can compute all distances from scratch. It is optimal up to constants: on the same path, the output of $u_2$ takes $n^C+1$ values, which requires $2^{S+1}-1\ge n^C+1$. On the networks of Theorem~\ref{thm:det} we have $D\le\log n+4$. With $S=O(\log^cn)$ the time is $\Omega(\sqrt n/\log n)$ by~(a), which is not $O(D\log^cn)$.
\end{proof}

\begin{remark}[size of $n$]
The bound~\eqref{eq:main} exceeds $1$ for $b=1$ and $S=0$ from $n=2^{13}$ on, and it exceeds $\log n+4$, the bound on the hop diameter, from $n=2^{24}$ on. For Theorem~\ref{thm:rand} the corresponding values are $2^{17}$ and $2^{29}$. Here and below, such values are taken over powers of two.
\end{remark}

\begin{remark}[small states]
For $S=\Theta(\log n)$ and constant $b$ Theorem~\ref{thm:rand} is tight up to polylogarithmic factors on networks of hop diameter $O(\log n)$. With the states $x(v)=d(s,v)$ an update can compute all distances from scratch with a static randomized algorithm, which takes $\tilde O(\sqrt{nD}+D)$ rounds with high probability~\cite{sssp}, and this is $\tilde O(\sqrt n)$ for $D=O(\log n)$.
\end{remark}

\begin{remark}[what the old outputs contain]
Before the update every path from $s$ into the rest of the network starts with an edge of weight $H$, and a path with two such edges costs at least $2H$. So $d(s,x_j)=H+W+\min_iM_{ij}+\ell+1$. The old outputs reveal the minimum of each column of $M$. An algorithm may store more, and Lemma~\ref{lem:info} accounts for everything that $S$ bits per node can hold.
\end{remark}

\section{One weight increase}\label{sec:inc}

A decrease opens a new short route. An increase can only close routes, so the instance must be built such that closing one edge reveals a row. We use a path along the private nodes that is cut at position $i$.

\begin{theorem}[weight increases]\label{thm:inc}
Theorems~\ref{thm:det} and~\ref{thm:rand} also hold, with edge weights in $\{1,\dots,n^2\}$, for one weight increase in place of the decrease. For every integer $\alpha$ with $1\le\alpha\le n/16$ they also hold for batches of exactly $\alpha$ weight increases.
\end{theorem}

\begin{proof}
Let $L=\lambda-2$, $h,Y,p,N,\ell$ and $W=2^L$ be as in Section~\ref{sec:dec}. The private part consists of a path $s=z_0,z_1,\dots,z_N$, nodes $v_1,\dots,v_N$ and $a_1,\dots,a_p$, and padding nodes joined to $s$. There are $n-(1+2N+p+|\Pub|)$ padding nodes, which is at least $n/16$ by Lemma~\ref{lem:par}(b). Put
\[
o_i=(N-i)(W+N)+1,\qquad H=(N+1)(W+N)+2W+\ell+4 .
\]
The weights are
\begin{itemize}
\item $1$ on the edges $z_{i-1}z_i$, on the paths of $\Pub$, on the edges $a_jc_{j,0}$ and on the edges to padding nodes;
\item $W$ on the edges $z_Na_j$, $o_i$ on the edges $v_iz_{i-1}$, and $W+M_{ij}$ on the edges $v_ia_j$, with $M\in\{0,\dots,W-1\}^{N\times p}$;
\item $H$ on the tree edges and on the edges $t_cc_{j,c}$.
\end{itemize}
Update $i$ raises the weight of $z_{i-1}z_i$ from $1$ to $H$. For a batch of $\alpha$ increases it also raises the weights of the edges to $\alpha-1$ fixed padding nodes from $1$ to $2$. These nodes have degree one, so this does not affect other distances.

\emph{Distances.} We claim that after update $i$
\begin{equation}\label{eq:inc}
d(s,x_j)=(i-1)+o_i+W+M_{ij}+\ell+1 .
\end{equation}
The path $z_0,\dots,z_{i-1},v_i,a_j,c_{j,0},\dots,c_{j,\ell}$ has this length. Since $(i-1)+o_i$ is largest for $i=1$, the length is at most $(N-1)(W+N)+2W+\ell+1<H$. So a shortest path uses no edge of weight $H$. As long as such a path has not visited an $a$-node, it stays among the padding nodes, $z_0,\dots,z_{i-1}$ and $v_1,\dots,v_i$, because the only neighbour of $v_k$ that is not an $a$-node is $z_{k-1}$. So it reaches its first $a$-node $a_{j'}$ through an edge $v_ka_{j'}$ with $k\le i$, at a cost of at least $(k-1)+o_k+W+M_{kj'}$.

If $k<i$, then $o_k-o_i=(i-k)(W+N)$ and
\[
(k-1)+o_k=(i-1)+o_i+(i-k)(W+N-1)\ \ge\ (i-1)+o_i+W ,
\]
so the path costs at least $(i-1)+o_i+2W$ when it reaches $a_{j'}$, and at least $\ell+1$ more to reach $x_j$. This is more than~\eqref{eq:inc}. If $k=i$ and $j'\ne j$, the path still has to go from $a_{j'}$ to $a_j$, because without the edges of weight $H$ the path of $x_j$ is connected to the rest only through $a_j$. It leaves $a_{j'}$ and enters $a_j$ through two different edges of weight at least $W$, since $a$-nodes are not adjacent and the nodes $c_{j',c}$ lead nowhere else. So it costs at least $(i-1)+o_i+W+2W+\ell+1$, again more than~\eqref{eq:inc}. If $k=i$ and $j'=j$, the cost is at least~\eqref{eq:inc}. This proves the claim. Since $i$, $o_i$, $W$ and $\ell$ are fixed, the outputs at $x_1,\dots,x_p$ determine row $i$.

\emph{Conclusion.} The changed edges lie inside $\Priv$, and the labels at $\Pub$ do not depend on $M$ or $i$. So we have an $(N,pL)$-family with the same parameters as in Section~\ref{sec:dec}, and the two proofs there apply. For the weights, $N+1\le n/8+2\le n/4$ and $W+N\le n/4+n/8+1\le n/2$ give $H\le n^2/8+n/2+\sqrt n/2+3\le n^2$. For the hop diameter, $z_k$ with $k<N$ reaches $c_{1,0}$ through $v_{k+1}$ and $a_1$ in three steps, $z_N$ reaches it in two, and padding nodes reach it through $s=z_0$ in four. Two nodes of $\Priv$ are at most $3+3$ steps apart, as each is at most three steps from $a_1$. So Lemma~\ref{lem:diam} applies.
\end{proof}

With unrestricted state a batch of $\alpha$ increases takes $O(\alpha+D)$ rounds \cite[Section~5]{src}.

\section{One bit per entry}\label{sec:bit}

In this section $L=1$: the matrix is $M\in\{0,1\}^{N\times p}$, and $h,Y,p,N$ are as in Lemma~\ref{lem:par} with $L=1$, so that $N=4(S+1)Y$. The network is the one of Section~\ref{sec:dec} with these parameters, and only the labels differ. In particular all edges $v_ia_j$ are present for communication, and the hop diameter is at most $\log n+4$.

\begin{lemma}\label{lem:bitpar}
Let $n\ge256$ and $64(S+1)\le n$. Suppose that labellings of this network, with one update for each $i$, form an $(N,p)$-family for some problem. Then every deterministic algorithm with space $S$ for this problem takes at least
\begin{equation}\label{eq:bit}
\min\Big\{\frac{\sqrt n}{\frac52\log n\cdot\Lambda},\ \frac n{64(S+1)}\Big\}
\end{equation}
rounds for some update of the family and some valid starting state. For $n\ge2^{14}$ and randomized algorithms as in Theorem~\ref{thm:rand}, the same holds with $9$ in place of $\frac52$.
\end{lemma}

\begin{proof}
We use Lemmas~\ref{lem:info} and~\ref{lem:par} with $L=1$ and $R=p$. In Lemma~\ref{lem:par}(d) the third term is at least $\frac25\sqrt n/(\log n\cdot\Lambda)$, and the first term $\sqrt n/4$ is larger than this. In the randomized case $p/3-2>(\sqrt n/2-1)/3-2=\sqrt n/6-7/3\ge\sqrt n/9$, because $\sqrt n\ge128$ and so $\sqrt n/18\ge7/3$. The third term in Lemma~\ref{lem:par}(e) is therefore at least $\sqrt n/(9\log n\cdot\Lambda)$. The expected time is treated as in the proof of Theorem~\ref{thm:rand}.
\end{proof}

\subsection{Breadth-first distances}

\begin{theorem}\label{thm:bfs}
Let $n\ge256$ and $64(S+1)\le n$. For every deterministic algorithm for breadth-first distances with space $S$ there are an $n$-node network of hop diameter at most $\log n+4$, a marking with a valid state, and a batch that marks one further edge, on which the algorithm takes at least~\eqref{eq:bit} rounds. For $n\ge2^{14}$ and randomized algorithms as in Theorem~\ref{thm:rand}, the bound holds with $9$ in place of $\frac52$.
\end{theorem}

\begin{proof}
The marked edges are the path edges, the edges $a_jc_{j,0}$, the edges to the padding nodes, and the edges $v_ia_j$ with $M_{ij}=1$. The tree edges, the edges $t_cc_{j,c}$ and the edges $sv_i$ are unmarked. Update $i$ marks $sv_i$. In the marked subgraph $s$ is then adjacent only to $v_i$ and padding nodes, and $x_j$ is connected to the rest only through $a_j$.

If $M_{ij}=1$, the distance of $x_j$ is $1+1+1+\ell=\ell+3$. If $M_{ij}=0$, every path from $v_i$ to $a_j$ between $v$-nodes and $a$-nodes has at least three edges, so the distance is at least $\ell+5$ or infinite. So the outputs reveal row $i$, and we have an $(N,p)$-family. Lemma~\ref{lem:bitpar} gives the bound.
\end{proof}

\subsection{Approximation within a factor below 3}

\begin{theorem}\label{thm:apx}
Let $n\ge256$, $64(S+1)\le n$ and $8/\sqrt n\le\eps<2$. Theorem~\ref{thm:bfs}, with its bounds for deterministic and randomized algorithms, also holds for $(3-\eps)$-approximate single-source shortest paths, with edge weights in $\{1,\dots,n\}$ and one weight decrease in place of the marked edge.
\end{theorem}

\begin{proof}
Let $K=\lceil2(\ell+2)/\eps\rceil$ and $H=3K+\ell+3$. The edge $v_ia_j$ has weight $K$ if $M_{ij}=1$ and $3K$ if $M_{ij}=0$. The tree edges, the edges $t_cc_{j,c}$ and the edges $sv_i$ have weight $H$, and all other edges have weight $1$. Update $i$ lowers the weight of $sv_i$ to $1$.

The path $s,v_i,a_j,c_{j,0},\dots,x_j$ has length $K+\ell+2$ or $3K+\ell+2$, which is less than $H$. So a shortest path to $x_j$ uses no edge of weight $H$, and it consists of $sv_i$, a path from $v_i$ to $a_j$ between $v$-nodes and $a$-nodes, and the path to $x_j$. A path from $v_i$ to $a_j$ other than the edge has at least three edges and costs at least $3K$. Hence $d(s,x_j)=K+\ell+2$ if $M_{ij}=1$, and $d(s,x_j)=3K+\ell+2$ if $M_{ij}=0$. Since $\eps K\ge2(\ell+2)$,
\[
(3-\eps)(K+\ell+2)=3K+3(\ell+2)-\eps K-\eps(\ell+2)<3K+\ell+2 .
\]
So a valid output at $x_j$ is less than $3K+\ell+2$ if $M_{ij}=1$ and at least $3K+\ell+2$ otherwise, and we have an $(N,p)$-family. It remains to bound the weights. From $\ell+2=Y+1\le\sqrt n/2+1$ and $1/\eps\le\sqrt n/8$ we get $K<n/8+\sqrt n/4+1$ and
\[
H=3K+Y+2\ \le\ \tfrac38n+\tfrac54\sqrt n+5\ \le\ n\qquad(n\ge256).
\]
Lemma~\ref{lem:bitpar} gives the bound.
\end{proof}

\subsection{Directed reachability}

\begin{theorem}\label{thm:dir}
Let $n\ge256$ and $64(S+1)\le n$. Theorem~\ref{thm:bfs}, with its bounds for deterministic and randomized algorithms, also holds for directed reachability with one newly marked arc. It also holds if the output of each node is its directed hop distance from $s$, or any value between this distance and a fixed multiple of it, with the output $\infty$ for nodes that are not reachable.
\end{theorem}

\begin{proof}
The marked arcs are those from $s$ to the padding nodes, $v_i\to a_j$ for $M_{ij}=1$, $a_j\to c_{j,0}$ and $c_{j,c}\to c_{j,c+1}$. The other edges carry no arc. Update $i$ marks the arc $s\to v_i$. No arc enters a node $v_{i'}$ with $i'\ne i$, and the only arc into $a_j$ that can be used comes from $v_i$. So $x_j$ is reachable if and only if $M_{ij}=1$, and then at distance $\ell+3$. Each of the outputs named in the theorem tells the two cases apart, and we have an $(N,p)$-family. Lemma~\ref{lem:bitpar} gives the bound.
\end{proof}

In the directed case the approximation factor does not matter, because the detours through three edges that limit Theorem~\ref{thm:apx} do not exist.

\subsection{Next hops}

Distances may be more than an application needs. For forwarding, each node only needs the name of a neighbour.

\begin{theorem}\label{thm:hop}
Let $n\ge256$ and $64(S+1)\le n$. Theorem~\ref{thm:bfs}, with its bounds for deterministic and randomized algorithms, also holds for next hops to $s$, with edge weights in $\{1,\dots,\lfloor\sqrt n/2\rfloor+6\}$ and one weight decrease in place of the marked edge.
\end{theorem}

\begin{proof}
We add the edge $st_\ell$ to the network. This is the further edge allowed in Definition~\ref{def:instance}, and it does not increase the hop diameter. Let $H=\ell+7$. The weights are $2$ on $v_ia_j$ if $M_{ij}=1$ and $4$ if $M_{ij}=0$; $1$ on the edges $t_\ell x_j$, the path edges, the edges $a_jc_{j,0}$ and the edges to padding nodes; $\ell+4$ on $st_\ell$; and $H$ on the tree edges, on the edges $t_cc_{j,c}$ with $c<\ell$ and on the edges $sv_i$. The largest weight is $H=Y+6\le\sqrt n/2+6$, and only the weights of the edges $v_ia_j$ depend on $M$. Update $i$ lowers the weight of $sv_i$ to $1$.

The path through $t_\ell$ shows $d(s,x_j)\le\ell+5<H$, so shortest paths from $s$ to the nodes $x_j$ use no edge of weight $H$. Since $h\ge1$, we have $\ell\ge1$, and the neighbours of $x_j$ are $c_{j,\ell-1}$ and $t_\ell$. We compare the lengths of the paths from $s$ that enter $x_j$ through each of them and avoid the edges of weight $H$.

Such a path that enters $x_j$ through $c_{j,\ell-1}$ without having visited $x_j$ before comes along the whole path from $a_j$. It reaches $a_j$ either through $v_i$, or through $t_\ell$ and another node $x_{j'}$. In the first case it costs at least $1+2$ up to $a_j$ if $M_{ij}=1$, and at least $1+\min\{4,3\cdot2\}=5$ if $M_{ij}=0$, and both values are attained by the edge $v_ia_j$. In the second case it costs more than $\ell+4\ge5$ up to $a_j$. The rest costs $\ell+1$. So the best such path has length $\ell+4$ if $M_{ij}=1$ and $\ell+6$ if $M_{ij}=0$.

A path that enters $x_j$ through $t_\ell$ has reached $t_\ell$ either by the edge $st_\ell$, at cost $\ell+4$, or from another node $x_{j'}$. In the second case, if $t_\ell$ was not visited before, the path came to $x_{j'}$ along the whole path from $a_{j'}$, which costs at least $1+2+(\ell+1)=\ell+4$, and the cost at $t_\ell$ is at least $\ell+5$. So the best such path has length $\ell+5$.

Hence the next hop of $x_j$ is $c_{j,\ell-1}$ if $M_{ij}=1$ and $t_\ell$ if $M_{ij}=0$, and there is no other choice. We have an $(N,p)$-family. The count of at most $h$ edges in Lemma~\ref{lem:cut} includes the edge $st_\ell$, and Lemma~\ref{lem:bitpar} gives the bound.
\end{proof}

\subsection{Consequences}

As in Corollary~\ref{cor:tradeoff}(b), a deterministic algorithm for one of the problems of Theorems~\ref{thm:bfs} to~\ref{thm:hop} that handles each such update in $\tau$ rounds, with $1\le\tau$ smaller than the first term in~\eqref{eq:bit}, needs $S+1\ge n/(64\tau)$. In particular, $O(\log n)$ rounds require $\Omega(n/\log n)$ bits at some node. The bound~\eqref{eq:bit} exceeds $1$ for $b=1$ and $S=0$ from $n=2^{21}$ on and $\log n+4$ from $n=2^{34}$ on. With $9$ in place of $\frac52$ these values are $2^{26}$ and $2^{39}$.

\section{Approximation within a factor below 5}\label{sec:five}

The factor $3$ in Theorem~\ref{thm:apx} comes from paths $v_i,a_{j'},v_{i'},a_j$ with three edges. If the edges between $v$-nodes and $a$-nodes form a graph without cycles of length four, the shortest detour has five edges. Such graphs have fewer edges, hence fewer bits, and the bound becomes weaker.

\begin{theorem}\label{thm:five}
Let $n\ge2$, $B=b\lceil\log n\rceil$,
\[
\beta=2\lambda(B+2),\qquad\kappa=\max\{\beta,\,8(S+1)\},
\]
and let $64\kappa^2\le n$ and $40\,n^{-2/3}\le\eps<4$. For every deterministic algorithm for $(5-\eps)$-approximate single-source shortest paths with space $S$ there are an $n$-node network of hop diameter at most $\log n$ with edge weights in $\{1,\dots,n\}$, a valid state, and a decrease of one weight, on which the algorithm takes more than
\begin{equation}\label{eq:five}
\frac12\min\Big\{\Big(\frac n{8\kappa\beta}\Big)^{1/3},\ \frac{\sqrt n}{4\kappa}\Big\}
\end{equation}
rounds.
\end{theorem}

\begin{proof}
\emph{Parameters.} Let $Y=2^h$ be the largest power of two with
\[
8\kappa\beta Y^3\le n\qquad\text{and}\qquad16\kappa^2Y^2\le n .
\]
For $Y=2$ these conditions read $64\kappa\beta\le n$ and $64\kappa^2\le n$, and they hold because $\beta\le\kappa$. So $h\ge1$, and $Y\le n$ gives $h\le\lambda$. Let $\ell=Y-1$, and let $q$ be a prime with $\kappa Y\le q\le2\kappa Y$, which exists by Bertrand's postulate. Let $r=\beta Y$. Then $r\le\kappa Y\le q$.

\emph{Points and lines.} Let $\F$ be the field with $q$ elements. The $v$-nodes are the $q^2$ points of $\F^2$. The $a$-nodes are the $p=rq$ lines $y=mx+c$ with $c\in\F$ and $m$ from a fixed set of $r$ slopes. A point and a line are joined by an edge if the point lies on the line. Each point lies on exactly $r$ of the lines, one for each slope, and two different points lie on at most one common line. Consider a path from a point $P$ to a line $G$ through $P$ in this bipartite graph that is not the single edge. It has an odd number of edges. A simple path with three edges $P,G',P',G$ would give two points on two different lines. So the path has at least five edges.

\emph{Instance.} The public part is the one of Section~\ref{sec:general} with $p=rq$ and $h$. The private part consists of $s$, the points, the lines, and padding nodes at $s$; the source is joined to each point, and the line $G$ with number $j$ is joined to $c_{j,0}$. We also write $x_G$ for $x_j$. There is one bit $M_{PG}$ for each of the $q^2r$ pairs of a point and a line through it. With
\[
K=\lceil4(\ell+2)/\eps\rceil,\qquad H=5K+\ell+3,
\]
the edge $PG$ has weight $K$ if $M_{PG}=1$ and $5K$ if $M_{PG}=0$. The tree edges, the edges $t_cc_{j,c}$ and the edges from $s$ to the points have weight $H$, and all other edges have weight $1$. Update $P$ lowers the weight of $sP$ to $1$.

\emph{Distances.} Let $G$ be a line through $P$. After update $P$ the path along the edge $PG$ shows that $d(s,x_G)\le5K+\ell+2<H$, so a shortest path uses no edge of weight $H$. Such a path starts with $sP$, goes from $P$ to $G$ between points and lines, and continues along the path to $x_G$. Every way from $P$ to $G$ other than the edge costs at least $5K$. So $d(s,x_G)=K+\ell+2$ if $M_{PG}=1$ and $d(s,x_G)=5K+\ell+2$ if $M_{PG}=0$. Since $\eps K\ge4(\ell+2)$,
\[
(5-\eps)(K+\ell+2)=5K+5(\ell+2)-\eps K-\eps(\ell+2)<5K+\ell+2 .
\]
So valid outputs at the $r$ nodes $x_G$ with $G$ through $P$ determine the $r$ bits at $P$. It is known in advance which lines pass through $P$. We have a $(q^2,r)$-family.

\emph{Size.} The network without padding nodes has $1+q^2+rq+|\Pub|$ nodes, with $|\Pub|=rqY+2Y-1$. Here $q^2\le4\kappa^2Y^2\le n/4$, $rqY\le2\kappa\beta Y^3\le n/4$ and $rq\le n/(4Y)\le n/8$, and $2Y\le\sqrt n/(2\kappa)\le n/8$. The sum is at most $3n/4\le n$.

\emph{Counting.} By Lemma~\ref{lem:info}(a), if the algorithm takes at most $T$ rounds on the family, then $T\ge Y$ or
\[
q^2r\le(S+1)|\Pub|+q^2Th(B+2).
\]
Since $rq\ge2$, we have $|\Pub|\le2rqY$, and $q\ge\kappa Y\ge8(S+1)Y$ gives $(S+1)|\Pub|\le2(S+1)Y\cdot rq\le q^2r/4$. So the second case gives $r\le2Th(B+2)\le2\lambda(B+2)T=\beta T$, that is, $T\ge Y$. Hence $T\ge Y$ in both cases. By the choice of $Y$, either $8\kappa\beta(2Y)^3>n$ or $16\kappa^2(2Y)^2>n$, so $Y$ is larger than~\eqref{eq:five}.

\emph{Hop diameter.} A padding node reaches some $c_{j,0}$ through $s$, a point and a line in four steps, the other nodes of $\Priv$ are closer, and two nodes of $\Priv$ are at most four steps apart. By Lemma~\ref{lem:diam} the hop diameter is at most $2h+6$. Since $Y\le\sqrt n/(4\kappa)$ and $\kappa\ge8$, we have $2h\le\log n-10$.

\emph{Weights.} We have $\lambda\ge1$ and $B\ge1$, so $\beta\ge6$, and $\kappa\ge8$. Then $n\ge64\cdot64=2^{12}$ and $Y^3\le n/(8\cdot8\cdot6)$, so $Y\le n^{1/3}/7$. From $K<4(Y+1)/\eps+1$ and $1/\eps\le n^{2/3}/40$ we get
\[
H=5K+Y+2\ <\ \frac{20(Y+1)}\eps+Y+7\ \le\ \frac{(Y+1)n^{2/3}}2+Y+7\ \le\ \frac n{14}+\frac{n^{2/3}}2+\frac{n^{1/3}}7+7\ \le\ n .\qedhere
\]
\end{proof}

If $b$ is constant and $8(S+1)\le\beta$, then $\kappa=\beta=\Theta(\log^2n)$ and the bound is $\Omega(n^{1/3}/\log^{4/3}n)$. In general it is of the order given in Table~\ref{tab:results}. An update in $O(\log n)$ rounds requires $\Omega(\sqrt n/\log n)$ bits at some node: for large $n$ either $64\kappa^2>n$ and $S+1>\sqrt n/64$, or~\eqref{eq:five} is $O(\log n)$, which requires $\kappa=8(S+1)$ and $S+1=\Omega(\min\{n/\log^5n,\ \sqrt n/\log n\})$. This is less than the $\Omega(n/\log n)$ bits for the problems of Section~\ref{sec:bit}. The smallest $n$ that satisfies the conditions of the theorem is $167{,}961{,}600$, for $b=1$ and $S\le201$. For $b=1$ and $S=0$ the bound~\eqref{eq:five} exceeds $\log n+4$ from $n=2^{48}$ on.

\begin{remark}[randomized algorithms]
For algorithms as in Theorem~\ref{thm:rand} the same family gives the bound~\eqref{eq:five} with $\frac13$ in place of $\frac12$. By Lemma~\ref{lem:info}(b), $T\ge Y$ or $\frac23r-1\le\frac14r+Th(B+2)$. In the second case $\frac5{12}\beta Y-1\le\frac12\beta T$, and $T\ge\frac56Y-2/\beta\ge\frac56Y-\frac13\ge\frac23Y$, since $\beta\ge6$ and $Y\ge2$.
\end{remark}

\section{Formal verification and numerical checks}\label{sec:checks}

\paragraph{Lean.}
The counting step and the choice of the parameters for deterministic algorithms are checked in Lean~4 (version 4.36.0-rc1, Mathlib revision \texttt{d875a8d}). The theorems listed here use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are in the folder \texttt{laif/batch-dynamic-sssp-space/lean} of \url{https://github.com/ssenge/LAIF}.
\begin{itemize}
\item \texttt{count\_bound\_states}: let $a$ map each $N\times p$ matrix of $L$-bit numbers to one string of at most $S$ bits for each of $Q$ nodes, and let there be $K$ further bits for each row and each matrix. If each row can be decoded from $a$ and the $K$ bits of this row, then $NpL\le(S+1)Q+NK$. With $Q=|\Pub|$ and $K=Th(B+2)$ this is~\eqref{eq:star} with $R=pL$. The assumption that the rows can be decoded is a hypothesis of the theorem. \texttt{count\_bound} is the same for an arbitrary finite set of advice, and \texttt{card\_bitStr} counts the strings of at most $S$ bits. Two further theorems show that the bound can be attained and that no decoder exists without advice and messages.
\item \texttt{param\_choice}: for $n\ge256$, $b\ge1$, $64(S+1)\le n(\lambda-2)$ and $h,p,N$ as in Lemma~\ref{lem:par}, the instances of Theorems~\ref{thm:det} and~\ref{thm:inc} have at most $n$ nodes, the latter with up to $n/16$ padding nodes, their weights $H$ are at most $n$ and $n^2$, and every integer $T$ with $T\ge Y$ or~\eqref{eq:star} is at least~\eqref{eq:main}.
\item \texttt{param\_choice\_bit}: the same for Section~\ref{sec:bit} with the bound~\eqref{eq:bit}, together with $2(S+1)|\Pub|\le Np$, the separation by the factor $3-\eps$, and the bound $3K+\ell+3\le n$ for $\eps\ge8/\sqrt n$.
\item \texttt{param\_choice\_girth}, \texttt{girth\_separation}, \texttt{girth\_weight}: for numbers $q,r,Y$ that satisfy the inequalities in the proof of Theorem~\ref{thm:five}, $r\le q$, the instance has at most $n$ nodes, the states of $\Pub$ hold at most half of the $q^2r$ bits, and the counting inequality implies $T\ge Y$. The separation by the factor $5-\eps$ is checked, and so is $H\le n$ under the hypothesis $20(\ell+2)/\eps+\ell+8\le n$.
\end{itemize}
For each of the three parameter theorems a further theorem gives numbers that satisfy all its hypotheses: $n=2^{16}$, $n=2^{40}$ and $n=2^{60}$, with $S=0$.

The Lean files contain no networks and no algorithms. The following is proved in this paper only: the distances and next hops in the instances, the hop diameter, Lemmas~\ref{lem:cut} and~\ref{lem:sim}, and so the hypothesis of \texttt{count\_bound\_states}; Lemma~\ref{lem:info}(b) and all constants for randomized algorithms; Corollary~\ref{cor:tradeoff}; and in Theorem~\ref{thm:five} the existence of the prime, the graph of points and lines, the closed form~\eqref{eq:five} and the hypothesis of \texttt{girth\_weight} for $\eps\ge40\,n^{-2/3}$. The Lean files prove the separate steps and do not combine them into one statement about algorithms.

\paragraph{Numerical checks.}
The scripts in the folder \texttt{sim} beside the Lean files build small instances and compute all distances exactly.
\begin{itemize}
\item For Theorem~\ref{thm:det}, five sizes with up to $607$ nodes and random matrices: the distances of Lemma~\ref{lem:dist} for every row, the bound $2h+6$ on the hop diameter, the edges of Lemma~\ref{lem:cut} in every round, and the simulation of Lemma~\ref{lem:sim} for one deterministic message rule. For Theorem~\ref{thm:inc}, the same for nine sizes and four kinds of matrices.
\item For Theorems~\ref{thm:bfs}, \ref{thm:apx} and~\ref{thm:hop}, five sizes with random, all-zero and all-one matrices; $\eps$ is $1/2$, $1/10$ or $1/100$. For Theorem~\ref{thm:dir}, four sizes. For Theorem~\ref{thm:five}, seven pairs $(q,r)$ with $q\le7$ and $\eps\in\{1/2,1/10,1/1000\}$, including the absence of cycles of length four.
\item The parameter choices were recomputed for thousands of triples $(n,S,b)$ with $n$ up to about $2^{62}$, including the constants $18$ and $9$ for randomized algorithms.
\end{itemize}
These instances are small and are not of the size that the theorems choose. The checks do not measure the rounds of an algorithm.

\section{Limits and open questions}

\begin{itemize}
\item For $S$ between $\sqrt n\log n$ and $n\log n$ the bound of Theorem~\ref{thm:det} is of order $n\log n/S$. It is open whether an algorithm can trade space for time at this rate, or at any rate between the two extreme cases.
\item The instances have hop diameter $O(\log n)$. How the bound changes with $D$ is not treated here.
\item Theorem~\ref{thm:five} loses against Theorem~\ref{thm:apx} since graphs without cycles of length four have fewer edges. We do not know whether $\sqrt n$ up to logarithmic factors is the right order for the factor $5-\eps$, or for larger factors in undirected networks.
\item The bounds concern the largest state of a node. They do not exclude algorithms in which a few nodes store much and the others little.
\end{itemize}

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}